\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{xcolor}
\usepackage[margin=0.9in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} % provide euro and other symbols
\else % if luatex or xetex
  \usepackage{unicode-math} % this also loads fontspec
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{% use microtype if available
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} % disable protrusion for tt fonts
}{}
\makeatletter
\@ifundefined{KOMAClassName}{% if non-KOMA class
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{% else
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{% if KOMA class
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} % add URL line breaks if available
\makeatletter
\@ifundefined{xmpquote}{}{}
\makeatother
\hypersetup{
  pdftitle={Reading a Cyclotomic Filter from Its Ideal},
  pdfauthor={Alexander Kolpakov --- Advent 2026},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Reading a Cyclotomic Filter from Its Ideal}
\author{Alexander Kolpakov --- Advent 2026}
\date{}

\usepackage{iftex}
\ifPDFTeX
  \usepackage{newpxtext,newpxmath}
\else
\fi
\usepackage{xcolor}
\definecolor{PublicationLink}{HTML}{154B64}
\hypersetup{colorlinks=true,allcolors=PublicationLink}
\usepackage{titlesec}
\titleformat{\section}{\normalfont\Large\bfseries\raggedright}{\thesection}{.65em}{}
\titleformat{\subsection}{\normalfont\large\bfseries\raggedright}{\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{2.6ex plus .6ex minus .3ex}{.9ex plus .2ex}
\titlespacing*{\subsection}{0pt}{1.9ex plus .4ex minus .2ex}{.6ex plus .2ex}
\makeatletter
\@ifclassloaded{book}{%
  \usepackage{fancyhdr}%
  \pagestyle{fancy}\fancyhf{}%
  \fancyhead[LE,RO]{\small\thepage}%
  \fancyhead[RE]{\small\itshape\nouppercase{\leftmark}}%
  \fancyhead[LO]{\small\itshape\nouppercase{\rightmark}}%
  \setlength{\headheight}{14pt}%
  \titleformat{\chapter}[hang]{\normalfont\huge\bfseries\raggedright}{\thechapter}{.65em}{}%
  \titlespacing*{\chapter}{0pt}{1.25\baselineskip}{1.15\baselineskip}%
}{}
\makeatother
\AtBeginDocument{%
  \setlength{\parindent}{1.15em}%
  \setlength{\parskip}{0pt plus .4pt}%
  \setlength{\abovedisplayskip}{8pt plus 3pt minus 3pt}%
  \setlength{\belowdisplayskip}{8pt plus 3pt minus 3pt}%
  \setlength{\abovedisplayshortskip}{3pt plus 2pt}%
  \setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}%
}
\begin{document}
\maketitle

Suppose we know how to measure a lattice vector and to rotate it, but
the basis in which it splits into two shorter blocks is hidden. Can we
recover the blocks and tell which vectors have least length? We study
this question in a tower of cyclotomic fields.

For a power of two \(n\), let \(K_n=\mathbb Q(\zeta_{2n})\), where
\(\zeta_{2n}\) has order \(2n\). The marked input consists of a positive
integral Gram matrix \(G\) and the matrix for multiplication by
\(\zeta_{2n}\) on the same lattice. We seek every nonzero vector of
least squared length \(x^{t}Gx\). Write \(\operatorname{av}\) for the
average over the embeddings of the field. Choosing a rational field
basis identifies the lattice with a fractional ideal \(I\) and its
squared length with \(\operatorname{av}(\alpha x\bar x)\) for a totally
positive \(\alpha\). Multiplying the metric by a filter means
multiplying this \(\alpha\) by the indicated field element.
The \hyperlink{filter-worked-example}{degree-sixteen example} starts with the two input matrices and ends with the complete list of shortest vectors.

At a binary step of degree \(m\), a positive filter of the form \[
  f=A+B\theta_a,\qquad \theta_a=\zeta_{2m}^{\,a}+\zeta_{2m}^{-a}
\] couples the even and odd coefficient blocks. The problem here is to
recover the entire sequence of these filters from the marked Gram. The
integer coefficients, their bit lengths and the odd exponents may differ
at every step. The test below reads the coefficient ratio using ordinary
integer rational reconstruction. Its cost is polynomial in the written
input length.

Write \(X_m=\zeta_{2n}^{\,n/m}\) and \(R_m=\mathbb Z[X_m]\) for each
power of two \(m\) dividing \(n\). At every step down the tower the new
generator is \(X_m^2\). The precise promise is as follows. For some
dyadic \(e\leq d\), there are a fractional ideal \(J\) of \(R_e\), a
nonzero \(c\in K_n\) and a totally positive real element
\(\beta\in K_e\) such that \[
 I=cJR_n,\qquad
 \alpha c\bar c=\beta\!
 \prod_{m=2e,4e,\ldots,n}
 \bigl(A_m+B_m(X_m^{a_m}+X_m^{-a_m})\bigr).
\] Here \(JR_n\) consists of sums of products of an element of \(J\) and
an element of \(R_n\); a fractional ideal is an ideal after
multiplication by a common integer denominator. Total positivity means
that every real conjugate is positive. The unknown \(c\) accounts for
the choice of coordinates. The matrices tell us how to take an inner
product and how to rotate a vector. They need not tell us a basis of
\(J\), any of the factors, or even the degree \(e\).

\textbf{Theorem.} Under this promise, suppose each outer filter has
\(B_m\ne0\) and \(A_m\ge3|B_m|\). A deterministic classical algorithm
finds the complete shortest shell in \[
                  2^{O(d)}\operatorname{poly}(\text{written bits}).
\] It needs only the Gram and scalar action, and may use an upper bound
on \(d\). One may absorb common positive rational factors in the base
metric, so normalize each pair to coprime integers with \(A>0\). The
small levels through degree eight can be absorbed in the base at
constant cost. The case \(d=O(\log n)\) gives polynomial time, and
\(d=O(\log^2 n)\) gives the literal bound
\(n^{O(\log n)}\operatorname{poly}(\text{written bits})\). At the
boundary \(A=3|B|\), mixed-block minimizers must be retained; the proof
below enumerates them with polynomial overhead. The theorem still
requires the stated tower structure and does not cover arbitrary
invariant metrics.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/HIDDEN_TRINOMIAL_TOWER_SVP.md}{Fixed-coefficient
theorem} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/RECURSIVE_NEAR_ISOMETRY.md}{Earlier
quantum descent}

\section{An integer congruence from an
ideal}\label{an-integer-congruence-from-an-ideal}

Write \(X=\zeta_{2n}\), let \(S\) be its supplied matrix and put
\(\langle b,c\rangle=b^tGc\). Each pair of input basis vectors gives an
element of \(R_n=\mathbb Z[X]/(X^n+1)\) by the formula \[
 h_{ij}=\sum_{k=0}^{n-1}\langle e_i,S^ke_j\rangle X^k.
\] To see what the calculation measures, choose any nonzero rational
vector \(b\) and identify \(S^k b\) with \(X^k\) for \(0\le k<n\). These
vectors are a rational basis because \(X^n+1\) is irreducible. Writing
the input lattice in this basis gives the fractional ideal \(I\), a full
integer lattice in \(K_n\) stable under multiplication by \(X\). If
\(e_i\) maps to \(x_i\), then \(h_{ij}=\alpha x_i\bar x_j\). Indeed the
average of \(X^j\) vanishes for \(0<|j|<n\), so
\(\operatorname{av}(tX^{-k})\) extracts the coefficient of \(X^k\) in
\(t\). Applying this to \(t=\alpha x_i\bar x_j\) gives precisely the
displayed inner product. The integer span of all these products is
\(V=\alpha I\bar I\), since the \(x_i\) form an integer basis of \(I\).
Thus the coefficient columns of the \(h_{ij}\) give a basis for \(V\) by
Hermite normal form, even when a generator of \(I\) is unknown. The
ideal quotient \(U/W\) consists of those field elements \(t\) for which
\(tW\subseteq U\). At a promised outer level \(V=(f)W\) with
\(\tau W=W\), since the remaining value ideal extends from the field
fixed by \(\tau\). Thus \(W\) cancels in \(V/\tau V\).

At degree \(m\) put \(R=O_{K_m}\) and let \(\tau\) negate
\(\zeta_{2m}\). Initially the public value ideal is
\(V=\alpha I\bar I\); at subsequent levels use the contracted ideal
defined below. On a true level \(V/\tau V=(f)/(\tau f)\). Put
\(D_0=V/\tau V\) and \(P=(R+D_0^{-1})^{-1}=R\cap D_0\), its integral
numerator in lowest terms. These are lattice operations on fractional
ideals. At an odd prime dividing both \(f\) and \(\tau f\), their sum
and difference would give \(A=B\theta_a=0\) in the residue field. But
\(\theta_a\) is a unit away from two, as \(1+\zeta_{2m}^{2a}\) has only
dyadic divisors. Coprimality excludes this possibility. At the dyadic
prime \(\mathfrak p=(1-\zeta_{2m})\), \(\theta_a\) has valuation two.
Since \(m\ge16\), the common valuation of \(f,\tau f\) is \(\delta=0\)
when \(A\) is odd and \(\delta=2\) when it is even. Thus
\(P=(f)\mathfrak p^{-\delta}\).

At degree \(m\ge16\), write \(x=X_m\). The ring is \(\mathbb Z[x]\) with
\(x^m=-1\). Modulo \(1-x\) this gives \(\mathbb F_2\). Moreover
\(2=\prod_{j\ {\rm odd},\,1\le j<2m}(1-x^j)\). Every factor has norm two
and belongs to \((1-x)\), so each generates that same prime ideal. For
odd \(a\), \(\theta_a=x^{-a}(1+x^{2a})\). The exponent \(m+2a\) is twice
an odd integer, so \(1+x^{2a}=1-x^{m+2a}\) generates the same ideal as
\(1-x^2\). Indeed these are conjugates in the half field, where each
generates the unique prime over two by the preceding product argument.
Now \(1-x^2=(1-x)(1+x)\) has valuation two upstairs. This explains
exactly the dyadic factor removed from the integral numerator when \(A\)
is even. The real subring is also explicit. Comparing coefficients under
conjugation expresses any real integer as an integer combination of
\(1\) and \(x^j+x^{-j}\). These sums are polynomials in \(x+x^{-1}\) by
the recurrence \(t_{j+1}=t_1t_j-t_{j-1}\). An odd winding is a field
automorphism, so the same description holds with \(x^a+x^{-a}\).

In the real field \(T=\mathbb Q(\theta_a)\), \(P\) is extended from
\(P_+=(f)(\mathfrak p\cap O_T)^{-\delta/2}\). The quotient \(O_T/P_+\)
is generated by ordinary integers as a ring. Indeed \(B\) is invertible
modulo its cardinality, since a prime dividing \(B\) cannot divide
\(f\). In the quotient \(\theta_a=-A/B\), and
\(O_T=\mathbb Z[\theta_a]\). Therefore its cardinality is exactly the
positive generator \(D\) of \(P\cap\mathbb Z\). In particular \[
 D=N_T(f)/2^{\delta/2}\ \ge\ (\sqrt5 A/3)^{m/2}/2
                                      >(A/2)^{m/2}/2.
\] Indeed \(\tau\) pairs \(\theta_a\) with \(-\theta_a\), so the paired
product divided by \(A^2\) is at least \(1-4B^2/A^2\ge5/9\). This
geometric-mean bound replaces the stronger pointwise bound used at
\(A\ge4|B|\). On a false input the algorithm can test that \(P_+R=P\)
and the quotient has order \(D\) before using the reconstruction. On all
inputs it verifies the final ideal equality.

\section{Reconstructing and distinguishing the
filters}\label{reconstructing-and-distinguishing-the-filters}

For every odd \(a\) modulo sign, compute the residue of \(-\theta_a\) as
an integer \(r\bmod D\) by integer linear algebra. If it has no such
representation, reject. Set \(H=\lfloor2(2D)^{2/m}\rfloor\), computed by
integer powers. A genuine pair satisfies \(A,|B|\le H\) and
\(A\equiv rB\bmod D\). Since \(A\ge3\) and \(m\ge16\), the preceding
bound gives \(D\ge625/2\), hence \(D\ge313\). Thus
\(2H^2\le8(2D)^{1/4}<D\). Enforce these inequalities or reject. Ordinary
continued fractions find the sole reduced fraction in this box:
\((rB-A)/(DB)\) differs from \(r/D\) by \(|A|/(D|B|)<1/(2B^2)\), so its
reduced form is a convergent. Its denominator is \(|B|\) because
\(\gcd(A,B)=1\). Test signs against the normalization, the dominance
inequality, and the exact equality
\((f^{\prime})/(\tau f^{\prime})=V/(\tau V)\) for the proposed filter
\(f^{\prime}\). The search is polynomial in \(\log D\), including failed
exponents.

Even different exponents and coefficient pairs cannot produce two
distinct passing field elements. For two passing filters their principal
ideals differ only by \(\mathfrak p^{\delta'-\delta}\). Orient the
quotient \(\gamma=f'/f\) to be integral, so \(N_K\gamma\) is 1 or 4. All
its embeddings are positive. Choose real \(s\) with \[
 \frac BA=\frac{s}{1+s^2},\qquad
 q=|s|\le q_0=\frac{3-\sqrt5}{2},\qquad
 f=\frac{A}{1+q^2}|1+s\zeta_{2m}^{\,a}|^2.
\] For the \(m\) roots \(z^m=-1\), the convergent geometric series gives
the finite Poisson identity \[
 \operatorname{av}_{z^m=-1}\frac{z^j}{|1+sz|^2}
   =\frac{(-s)^j-(-s)^{m-j}}{(1-q^2)(1+q^m)}
                  \qquad(0\le j<m).
\] The constant coefficient is at most \(1/(1-q^2)\). Every other
numerator has absolute value at most \(q\). Also \[
             \operatorname{GM}(f)
                =\frac{A}{1+q^2}(1+q^m)^{2/m}.
\] An odd winding permutes these roots. Reindex so the first filter has
winding one, and write \(q'\) for the analogous parameter of the second
filter. The constant and odd Fourier coefficients, followed by the norm
comparison, give \[
 \begin{aligned}
 \operatorname{av}(\gamma)
 &\le (N_K\gamma)^{1/m}
       \left(\frac{1+q^m}{1+(q')^m}\right)^{2/m}
       \frac{1+(q')^2+2qq'}{1-q^2}\\
 &\le 4^{1/m}(1+q_0^m)^{2/m}
       \frac{1+3q_0^2}{1-q_0^2}
       \le1.835631619<2 \qquad(m\ge16).
 \end{aligned}
\] The strict bound does not depend on numerical quadrature: use
\(q_0^2<73/500\), \(4^{1/m}<11/10\), and
\((1+q_0^m)^{2/m}<1000001/1000000\). Their product with \(719/427\) is
less than two. The normalized trace of an algebraic integer in this
dyadic power basis is its integer constant coefficient. Thus
\(\operatorname{av}(\gamma)=1\); AM--GM and \(N_K\gamma\ge1\) force
\(\gamma=1\). Merge identical field elements returned by different
parameter conventions.

Divide \(V\) by the recovered principal ideal, contract to the
half-field and verify extension back. There are \(O(n)\) odd-winding
comparisons in total. For the bit bound start with integral \(V\) after
clearing the Gram denominator. If \(W=V/(f)\) passes the extension
check, then \(W=\tau W\) and \(W=\mathfrak p^{-\delta}(V+\tau V)\). At
odd primes its valuations stay nonnegative. Its dyadic valuation in the
next field is \((v_{\mathfrak p}V-\delta)/2\) and stays at least \(-2\).
Each contracted ideal still contains the original rational integer ideal
\(V_{\rm initial}\cap\mathbb Z\): division by an integral principal
ideal only enlarges an ideal. These inclusions give polynomial-bit HNF
bases throughout, including failed terminal trials. The accumulated
product has polynomial bit length since each coefficient bound comes
from such an ideal and field heights add under multiplication. The
stopping degree can be enlarged to eight if necessary.

\section{From the recovered factors to all
minimizers}\label{from-the-recovered-factors-to-all-minimizers}

At a proposed outer level, the candidate \(f'\) must satisfy the exact
test \((f')/(\tau f')=V/(\tau V)\). Retain the current degree as a
possible base before trying to remove the next filter. After a
successful test save the factor and pass to \((V/(f'))\cap K_{m/2}\),
checking that its extension equals \(V/(f')\). Stop this scan at the
first failure or at degree eight. For \(n\leq8\) use the input lattice
directly. The uniqueness argument above permits only one path. A useful
bound on the arithmetic is obtained by taking \(N\) to be the positive
generator of \(V_{\rm initial}\cap\mathbb Z\). At every saved level the
valuation bounds give \(NR_m\subseteq V_m\subseteq \tfrac12 R_m\). Hence
\(2N\tau V_m\subseteq NR_m\subseteq V_m\), so the reconstruction modulus
\(D\) divides \(2N\).

Try the saved degrees in increasing order. At degree \(s=n\) the base is
the whole input. At a trial degree \(s<n\) put \(E=K_s\), let
\(\alpha_0\) be \(\alpha\) divided by the product of the recovered
factors above \(E\), and use \(\sigma(X_n)=X_n^{1+2s}\). This generates
the group fixing \(E\). For \(s\ge2\), repeated squaring of \(1+2s\)
increases the power of two dividing its difference from one by exactly
one each time, giving order \(n/s\) modulo \(2n\). Set
\(J'=I/(\sigma I)\) and \(w=\sigma(\alpha_0)/\alpha_0\). Check
\(J'\overline{J'}=wR_n\) first. For this totally positive \(w\),
\href{https://arxiv.org/pdf/1706.07373\#page=2}{Lenstra and Silverberg,
Theorem 1.3} decide in deterministic polynomial time whether
\(J'=uR_n,\ u\bar u=w\), and return such a \(u\) if it exists. Failure
rules out this trial degree. For each root-of-unity multiple \(u\) of
the returned generator, solve \(x=u\sigma x\) by rational linear
algebra. Discard the trial multiplier if the solution space is zero.
Otherwise choose one nonzero solution \(l\). The ratio of any two
nonzero solutions is fixed by \(\sigma\), so the space is precisely
\(lE\). Since \(l/\sigma l=u\), the quantity \(\alpha_0l\bar l\) is
fixed by \(\sigma\). Intersect this space with \(I\) by integer linear
algebra. Check that the intersection and its first \(n/s-1\) rotations
are pairwise orthogonal in the new metric and together span \(I\) over
the integers.

For a promised trial, write \(I=cJR_n\) in the true base field. Then
\(c/\sigma c\) generates \(J'\) with the required absolute square. All
other such generators differ by an algebraic unit of absolute value one
at every embedding. Such a unit is a root of unity: its powers have
monic integer minimal polynomials of bounded degree and bounded
coefficients, so only finitely many powers are distinct. Try all \(2n\)
roots of unity as multipliers of the returned generator. The true choice
fixes \(cE\); the coefficient blocks \(X_n^j cJ\) then span \(I\) and
are orthogonal, since the relative trace of \(X_n^{i-j}\) vanishes for
\(0<|i-j|<[K_n:E]\). Any trial passing those same two checks gives an
actual decomposition on which the ascent below is valid.

Only after these checks does the algorithm enumerate vectors in the
base. The true base passes, with the levels through eight absorbed when
necessary. Thus the first successful degree is at most \(\max(8,e)\).
\href{https://cseweb.ucsd.edu/~daniele/papers/Voronoi.pdf\#page=8}{Micciancio
and Voulgaris, Theorem 3.1 and Corollary 3.2} compute the vectors
defining the Voronoi cell in time \(2^{O(s)}\) up to polynomial bit
cost. Every shortest vector \(v\) defines a facet: at \(v/2\) the origin
and \(v\) are the only nearest points, by the triangle inequality and
its equality case. Keeping all least-length entries therefore gives the
full base shell. Throughout the ascent retain vectors in the input
coordinates. In these coordinates multiplication by \(X_m\) is the known
matrix \(S^{n/m}\), so each retained \(u+X_m v\) can be returned
directly.

Reinsert the filters one level at a time. Put \(X=\zeta_{2m}\),
\(Y=X^2\), \(a=2h+1\), \(\epsilon=\operatorname{sign}(B)\), and let
\(q_-\) be the preceding child metric, with minimum \(\mu_-\). Write a
word as \(x=u+Xv\). The two child rotations \(U=Y^{h+1}\) and
\(W=Y^{-h}\) are distinct isometries, and completing squares gives \[
 \begin{aligned}
 q_f(u+Xv)={}&(A-2|B|)\bigl(q_-(u)+q_-(v)\bigr)\\
 &+|B|\bigl(q_-(u+\epsilon Uv)+q_-(u+\epsilon Wv)\bigr).
 \end{aligned}
\] If both blocks are nonzero, their first two energies sum to at least
\(2\mu_-\). At least one of the last two words is nonzero because
\((U-W)v\ne0\). Hence \[
                 q_f(u+Xv)\ge(2A-3|B|)\mu_-\ge A\mu_-.
\] Pure child minima have energy \(A\mu_-\). If \(A>3|B|\), only those
two pure positions minimize. At \(A=3|B|\), equality requires
\(q_-(u)=q_-(v)=\mu_-\) and either \(u=-\epsilon Uv\) or
\(u=-\epsilon Wv\). For every listed child minimum \(v\), test these two
partners at the exact physical energy. Together with the two pure
positions there are at most four candidates per child minimum. Through
the tower the shell grows by at most \([K_n:E]^2\), so listing all mixed
ties fits the claimed complexity.

The boundary is sharp for the pure-block conclusion. In the degree-eight
child take \((1-Y)O_{K_8}\) with coefficient metric, whose minimum is
two. At degree sixteen take winding \(a=1\). The mixed word
\((X-1)(1+X^2)\) then has energy \(4A-6B\) for \(B>0\), while the pure
minimum is \(2A\). It ties when \(A=3B\) and is shorter when
\(2B<A<3B\). This is not a lower bound against other algorithms below
the stated dominance condition.

\section{A degree-sixteen reconstruction}\label{filter-reader-coordinates}
\hypertarget{filter-worked-example}{}
Number the input vectors \(e_0,\ldots,e_{15}\). The scalar action is
\[
 S e_0=e_1+e_2,\qquad S e_i=e_{i+1}\ (1\le i<15),\qquad
 S e_{15}=-e_0+e_1.
\]
On indices \(1,\ldots,15\), the Gram matrix is tridiagonal with
diagonal \(7\) and adjacent entries \(2\). The nonzero entries of its
first row are \(G_{00}=18\), \(G_{01}=9\), \(G_{02}=2\) and
\(G_{0,15}=-2\), with the first column given by symmetry.
Take \(b=e_0\). From \(S e_0=(1+S)e_1\) we read
\(e_i\leftrightarrow X^i/(1+X)\) for \(1\le i\le15\) and
\(e_0-e_1\leftrightarrow 1/(1+X)\). Hence \(I=(1+X)^{-1}R_{16}\).
Writing \(\theta=X+X^{-1}\), the Gram correlations of \(e_0\) give
\[
 \alpha=h_{00}=18+11\theta+2(X^2+X^{-2})
              =(2+\theta)(7+2\theta).
\]
As \((1+X)(1+X^{-1})=2+\theta\), the value ideal is
\((7+2\theta)R_{16}\). Both real factors of \(\alpha\) are positive
at every embedding.

Here \(\tau X=-X\) and the integral numerator \(P\) equals
\((7+2\theta)R_{16}\). The minimal polynomial of \(\theta\) is
\(F(t)=\bigl((t^2-2)^2-2\bigr)^2-2\), by three successive doublings of the
angle. The real quotient has cardinality
\(D=2^8 F(-7/2)=2{,}718{,}689\), and \(-\theta\) has integer
residue \(r=1{,}359{,}348\) in this quotient. The reconstruction bound is \(H=13\).
Since \(2r-D=7\), winding one recovers \((A,B)=(7,2)\).
For the other odd windings one can use \(t_0=2,\ t_1=-r\) and
\(t_{j+1}=t_1t_j-t_{j-1}\pmod D\) to compute
\(t_j=X^j+X^{-j}\pmod P\).
Testing \(A\equiv -t_jB\pmod D\) in the same box for
\(j=3,5,7,9,11,13,15\) leaves only \((j,A,B)=(15,7,-2)\).
It gives the same field element, since \(X^{15}+X^{-15}=-\theta\).

After division by the recovered filter the form on \(I\) is
\(q_0(x)=\operatorname{av}(|(1+X)x|^2)\). Put \(c=(1+X)^{-1}\).
For the half-field \(E=\mathbb Q(X^2)\), the generator
\(u=c/\tau c=(1-X)/(1+X)\) acts by \(u\tau(cz)=c\tau z\).
The fixed lattice is therefore \(c\mathbb Z[X^2]\), and its rotation
by \(X\) supplies the odd powers. In these two blocks \(q_0\) is just
the sum of squared integer coefficients. The child has minimum one
attained by the sixteen signed even monomials \(\pm cX^{2j}\)
for \(0\le j<8\). With the filter restored, a pure child minimum
costs \(7\), and the mixed-block lower bound is \(2\cdot7-3\cdot2=8\).
Thus the complete shell, written in the original input basis, is
\[
       \{\pm(e_0-e_1)\}\ \cup\ \{\pm e_i:1\le i\le15\}.
\]
For instance \(q(e_0-e_1)=18-2\cdot9+7=7\). All 32 vectors are
accounted for by the two block positions.

\section{Scope, prior work and
checks}\label{scope-prior-work-and-checks}

Write \(g=(\det G)^{1/n}\) for the squared determinant scale, \(\mu\)
for the squared minimum, and \(d_E=[E:\mathbb Q]\) for the actual base
degree. The choice \((A,B)=(4,1)\) at every level already gives a family
whose normalized minimum grows as \((n/d_E)^{0.10003\ldots}\) times the
normalized base minimum. The older quantum algorithm and this growth
calculation are in the repository. Its per-level hypotheses also cover
arbitrary-height factors with \(A\ge4|B|\). The fixed-coefficient
classical theorem already supplies the hidden-base recovery, and earlier
hidden-band recognition handles a single narrow free profile of
arbitrary height. Here the ideal quotient isolates each filter, rational
reconstruction reads its unknown coefficients, and uniqueness across
windings prevents branches from accumulating. The additional
\(A\ge3|B|\) argument prices the mixed boundary ties.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/RECURSIVE_NEAR_ISOMETRY.md}{Earlier
quantum theorem} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/HIDDEN_TRINOMIAL_TOWER_SVP.md}{Fixed-coefficient
classical theorem} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/HIDDEN_BAND_METRIC_RECOVERY.md}{Hidden-band
recognition}

For the constant \((3,1)\) tower, the minimum multiplier is three and
the determinant-scale multiplier at degree \(m\) is \[
 \frac{3+\sqrt5}{2}(1+q_0^m)^{2/m}.
\] The product of the correction factors is bounded independently of the
tower length. Consequently \[
 \frac\mu g\asymp
 \left(\frac n{d_E}\right)^{\log_2(6/(3+\sqrt5))}
 \frac{\mu_{\rm base}}{g_{\rm base}},\qquad
 \log_2\frac6{3+\sqrt5}=0.19647867346\ldots .
\] This is an unbounded normalized-minimum family under the stated
structural promise, not a universal determinant-ratio guarantee.

The original four marked-input checks in degrees 16 and 32 recovered
primitive coefficients of up to 259 bits. Of 48 winding trials, eight
reached a bounded rational lift and four passed all checks. A separate
full-Gram replay checked the complete signed shells on two
fixed-coefficient towers. The arbitrary-height checks exercise
coefficient recognition; the general prescribed-generator step and
arbitrary nonprincipal-base guarantee rest on the proof.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/dyadic_winding_reconstruction.gp}{Original
recognition replay} ·
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/code/experiments/dyadic_metric_cascade.gp}{Fixed-coefficient
shell replay}

Four further cases were frozen for the \(A\ge3|B|\) extension before
their outcomes: two boundary filters, including negative \(B\), and two
with 128-bit \(B\) and \(A=3B+1\). All four recovered the correct field
element, using 48 winding trials, eight bounded rational lifts and four
acceptances. Only the dominance gate of the original recognizer was
changed. An independent replication of the degree-sixteen boundary above
found squared minimum six and exactly 256 signed minimizers: 112 pure
even, 112 pure odd and 32 mixed. Direct physical enumeration and PARI
agreed on the entire signed set. Of 112 even child roots, 16 had two
mixed partners and 96 had none. The frozen archive retains the original
source, protocol, failed trials and results; these are classical checks,
not a run of a quantum algorithm.
\href{https://github.com/sashakolpakov/hooiwagen/blob/main/notes/research-audits/hidden-trinomial-tower/three-boundary/README.md}{Frozen
extension archive and replay}

\par\smallskip\noindent OpenAI Codex assisted with the mathematical arguments, drafting and computational checks.
\par\smallskip\noindent Related material appears in \href{https://github.com/sashakolpakov/hooiwagen/blob/main/manuscripts/reference/main.pdf#nameddest=ref:cyclotomic-filters}{Integral metrics, tensor tags, and exact lattice readout}.
\end{document}